\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage{mathpazo}
\usepackage[margin=1.18in,top=1.06in,bottom=1.08in,headheight=15pt]{geometry}
\usepackage{fancyhdr,pgfplots}
\pgfplotsset{compat=1.17}
\usepackage{microtype}
\usepackage[colorlinks=true,allcolors=teal!55!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\Str}{Str}
\DeclareMathOperator{\Scal}{Scal}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Div}{div}

\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\Dhat}{\widehat D}
\newcommand{\Ehat}{\widehat{\mathcal E}}
\newcommand{\Ohat}{\widehat\Omega}
\newcommand{\Alt}{\mathcal D}
\newcommand{\cs}{\operatorname{CS}_{e}}
\newcommand{\vp}{\dot\partial}

\title{Angular forms and the Gauss--Bonnet--Chern formula for generalized Lagrange metrics}
\author{Xuxin Rao}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We derive a sphere bundle formula for the Euler characteristic using Miron's metric connection on a positive generalized Lagrange space. The angular form need not have unit fiber integral. In dimension four its fiber integral has differential given by a contraction of mixed and vertical curvature. For round cone fibers the uncorrected integral is $a^2(2-a^2)\chi(M)$ even when both skew deflections vanish. For conformal metrics the angular integral is one minus half the mean squared norm of the vertical skew deflection. We prove that an oriented four-manifold admits a degree-zero metric with Einstein vertical geometry and positive nondegenerate skew deflection exactly when it admits a compatible almost complex structure. For semibasic connections we also prescribe Euler densities on surfaces and locally in dimension four.
\end{abstract}
{\small\noindent\textbf{Keywords.} Generalized Lagrange metric, Euler form, vertical curvature, deflection tensor, almost complex structure.\par
\par}

\section{Introduction}
Let $M$ be a closed connected oriented manifold of dimension $m=2p\ge2$. A smooth positive definite symmetric form $g_{x,y}$ on $T_xM$, defined for $0\ne y\in T_xM$, need neither be homogeneous in $y$ nor be the fiber Hessian of a Lagrangian. Given a nonlinear connection, the construction of Miron and Anastasiei \cite[Ch. X, \S\S2--3]{14} supplies a metric connection $D$ on the pullback of $TM$. Its curvature has horizontal, mixed and vertical components $R,P,S$. Our starting question is which of these components one detects by integrating the Euler form of $D$ against the angular form of the tautological direction.

There is a basic difficulty. The pullback bundle on the slit tangent bundle has a nowhere vanishing section. Its Euler form $E$ is exact, and the natural angular primitive $\Psi$ satisfying $d\Psi=-E$ need not integrate to one on a sphere of directions. Write
\[
  m_D(x)=\int_{\Sigma_x}\Psi
\]
for this integral, where $\Sigma_x$ meets each positive ray transversely once. The function $m_D$ depends only on the vertical connection and the chosen hypersurfaces. Its differential can detect the mixed curvature of the full connection.

Chern's angular form \cite{5} and transgression of the Euler polynomial \cite{6} give a comparison form $T$. With $E_0$ the pullback of a Riemannian Euler form, we obtain
\begin{equation}\label{eq:1.1}
  \chi(M)=\int_\Sigma \Psi\wedge E+\int_\Sigma T\wedge(E+E_0).
\end{equation}
The transgression argument works for any metric connection on the pullback bundle. The specific geometry enters through the computation of the two terms for Miron's connection. In particular, even an everywhere vanishing skew deflection does not make the second integral vanish.

\subsection*{Relation to earlier work}
The Gauss--Bonnet problem in Finsler geometry has been studied by Bao and Chern \cite{1}, Lackey \cite{11} and, for real Finsler vector bundles, Zhao, Yuan and Shen \cite{18}. Variation of the indicatrix volume is one source of correction terms in this literature. The integral $m_D$ involves derivatives of the metric in the fiber. Even for a Riemannian cone in each fiber it involves the scalar curvature of the link. This is the three-dimensional instance of the cone transgression described by Cibotaru and Moroianu \cite[\S4, preprint]{7}.

Feng and Li \cite{9} use the superconnection formalism of Mathai and Quillen \cite{12} to obtain a formula on the Finsler sphere bundle. In particular, Lemma 3 and equations (2.16), (2.19)--(2.21) of their preprint treat the Chern connection. A semibasic connection has zero vertical curvature. Miron's full metric connection can have $S\ne0$ even on a single Euclidean vector space with a direction-dependent metric. We give the Pfaffian computation for the latter connection first. In Sections 7--8 we return to semibasic connections to compare the resulting local representatives of the Euler class.

\subsection*{Main consequences}
Theorem~\ref{stmt:3.1} shows that $E=0$ on $\Sigma$ forces $m_D=0$ whenever $\chi(M)\ne0$. In four dimensions we compute $m_D$ for cones and conformal metrics. Theorem~\ref{stmt:4.2} gives both terms of \eqref{eq:1.1} separately. Theorem~\ref{stmt:5.1} relates the vertical skew deflection to $\pi_*\mathfrak p(P,S)$ and to the vertical trace in the split Einstein equations of \cite{15}. These are statements for positive definite metrics.

A second application concerns the sign of the square of the vertical skew deflection. Theorems 6.2 and 6.3 distinguish the restrictions that follow from vertical flatness from those that persist for arbitrary vertical curvature. The distinction leads to a question about families of contact structures on tangent spheres.

\section{The connection and its angular form}
Write $\pi:T^\circ M=TM\setminus 0\longrightarrow M$ and $\mathcal V=\pi^*TM$. We regard a generalized Lagrange metric as a metric on $\mathcal V$. All data are smooth on their stated domains. Let $\Sigma\subset T^\circ M$ be a smooth bundle of star-shaped hypersurfaces as in the introduction. Orient each fiber by the outward radial direction first, and orient $\Sigma$ by base followed by fiber. Fiber integration takes the base differentials first, so that $d\pi_*=\pi_*d$ on forms for these closed fibers \cite{4}.

\subsection{Miron's connection}
Fix a nonlinear connection $N$ and put
\[
  \vp_i=\partial_{y^i},\qquad \delta_i=\partial_{x^i}-N_i^a\vp_a,\qquad \delta y^a=dy^a+N_i^a dx^i.
\]
We use the connection induced by the canonical metric distinguished connection of the pair $(g,N)$ \cite{14}. In a coordinate frame it is $D=d+\omega$, where
\begin{equation}\label{eq:2.1}
  \begin{aligned}\omega^i{}_j&=L^i{}_{jk}dx^k+C^i{}_{jk}\delta y^k,\\ L^i{}_{jk}&=\tfrac12g^{is}(\delta_jg_{sk}+\delta_kg_{js}-\delta_sg_{jk}),\\ C^i{}_{jk}&=\tfrac12g^{is}(\vp_jg_{sk}+\vp_kg_{js}-\vp_sg_{jk}).\end{aligned}
\end{equation}
In particular the vertical connection is the Levi-Civita connection on each punctured tangent space. Our convention is $D^2(X,Z)=[D_X,D_Z]-D_{[X,Z]}$, with horizontal differentials first in the mixed term,
\begin{equation}\label{eq:2.2}
  \Omega=d\omega+\omega\wedge\omega=\tfrac12 R_{ij}dx^i\wedge dx^j+P_{ia}dx^i\wedge\delta y^a+\tfrac12 S_{ab}\delta y^a\wedge\delta y^b=R+P+S.
\end{equation}
Here the coefficients are endomorphisms. The choice of $N$ is part of the data throughout.

Let $Y(x,y)=y$ and $\ell=Y/|Y|_g$. The horizontal and vertical deflections $\mathsf H,\mathsf V$ are specified by
\begin{equation}\label{eq:2.3}
  \begin{aligned}(DY)^i&=\mathsf H^i{}_jdx^j+\mathsf V^i{}_j\delta y^j,\\ \mathsf H^i{}_j&=y^kL^i{}_{kj}-N^i_j,\qquad \mathsf V^i{}_j=\delta^i_j+y^kC^i{}_{kj}.\end{aligned}
\end{equation}
Following \cite[(2.1)]{15}, lower the first index with $g$ and set
\[
  F_{ij}=\tfrac12(\mathsf H_{ij}-\mathsf H_{ji}),\qquad f_{ij}=\tfrac12(\mathsf V_{ij}-\mathsf V_{ji}).
\]
We use $f$ for the two-form with these components and the usual factor $1/2$ in the sum over ordered pairs. The tensors $F,f$ are called electromagnetic tensors in that model. No field equation is needed in their definition.

\subsection{Two transgressions}
Use an auxiliary Riemannian metric $h$ on $M$. The positive square root gives an orientation-preserving isometry $A=(h^{-1}g)^{-1/2}$ from $(\mathcal V,h)$ to $(\mathcal V,g)$. Set
\[
  D_0=A\circ \pi^*\nabla^h\circ A^{-1},\qquad \Omega_0=D_0^2,\qquad \theta=D-D_0.
\]
When working in the $h$ frame we transport both the connection and the unit section by $A^{-1}$. In oriented orthonormal frames let
\[
  \mathfrak p(B_1,\ldots,B_p)=\frac{\varepsilon_{i_1\ldots i_m}}{(2\pi)^p2^p p!}B_1^{i_1}{}_{i_2}\wedge\cdots\wedge B_p^{i_{m-1}}{}_{i_m}.
\]
Repeated indices are summed and $B^{[j]}$ denotes $j$ consecutive arguments. The Euler forms are $E=\mathfrak p(\Omega^{[p]})$ and $E_0=\mathfrak p(\Omega_0^{[p]})=\pi^*e(h)$, with positive sectional curvature on the unit round sphere. For metric connections define
\[
  \cs(D_1,D_2)=p\int_0^1\mathfrak p\big(D_1-D_2,(\Omega_t)^{[p-1]}\big)\,dt,\qquad \Omega_t=(D_2+t(D_1-D_2))^2.
\]
On $T^\circ M$ we define the following tensors and forms and use the same symbols for their restrictions to $\Sigma$.
\begin{equation}\label{eq:2.4}
  \begin{gathered} Z=D\ell=|Y|_g^{-1}(\Id-\ell\ell^\top)DY,\quad K=Z\ell^\top-\ell Z^\top,\quad B=Z\wedge Z^\top,\\ \Psi=-\cs(D,D-K),\qquad T=\cs(D,D_0).\end{gathered}
\end{equation}
Transposes are taken in orthonormal frames. Since $(D-K)\ell=0$, the curvature of $D-K$ has a zero row and column in a frame ending in $\ell$. Its Euler form vanishes. Differentiating the invariant polynomial along the affine path and using the Bianchi identity gives
\begin{equation}\label{eq:2.5}
  d\Psi=-E,\qquad dT=E-E_0,\qquad d(\Psi+T)=-E_0.
\end{equation}
\begin{lemma}\label{stmt:2.1}
On every fiber $\int_{\Sigma_x}(\Psi+T)=1$.
\end{lemma}
\begin{proof}
On $[0,1]\times \Sigma_x$ take the connection $D_0+s\theta$ with ordinary differentiation in $s$. Construct the two transgressions there, keeping the same unit section. Their sum is closed by \eqref{eq:2.5}, since $E_0$ pulls back from a point. Stokes' theorem reduces the calculation to $s=0$, where $T=0$. In the $h$ frame the connection in this fiber is trivial and the section is $v=A^{-1}\ell$. The map $v:\Sigma_x\to S_h(T_xM)$ has degree one. Indeed, the normalized straight-line homotopy of positive operators from $A^{-1}$ to $\Id$ ends at radial projection.

For the trivial connection on the unit sphere, choose $v=e_m$ and $w^\alpha=dv^\alpha$ for $\alpha<m$. Then $K^\alpha{}_m=w^\alpha$ and the tangent block of the curvature along $D-K+tK$ is $(1-t^2)w^\alpha\wedge w^\beta$. Since $dS=-w^1\wedge\cdots\wedge w^{m-1}$ at this point, contraction gives
\[
  \Psi_{\mathrm{flat}}=\frac{2p(m-1)!}{(2\pi)^p2^p p!}\int_0^1(1-t^2)^{p-1}\,dt\,dS=\frac{(p-1)!}{2\pi^p}dS.
\]
Rotation invariance extends this identity over the sphere. The coefficient is the reciprocal of its area.
\end{proof}

\section{A corrected Euler density}
\begin{theorem}\label{stmt:3.1}
For the data of Section 2, the following $m$-form represents $e(TM)$ over $\mathbb R$.
\begin{equation}\label{eq:3.1}
  \mathcal E_D=\pi_*\big(\Psi\wedge E+T\wedge(E+E_0)\big)=e(h)-d\pi_*(\Psi\wedge T).
\end{equation}
In particular \eqref{eq:1.1} holds. The angular integral $m_D=\pi_*\Psi$ satisfies
\begin{equation}\label{eq:3.2}
  dm_D=-\pi_*E,\qquad \int_\Sigma(\Psi+T)\wedge E=\int_M m_D\,e(h).
\end{equation}
If $E$ vanishes on $\Sigma$ and $\chi(M)\ne0$, then $m_D$ vanishes identically.
\end{theorem}
\begin{proof}
Both transgression forms have odd degree. Thus \eqref{eq:2.5} gives
\[
  \Psi\wedge E+T\wedge(E+E_0)=(\Psi+T)\wedge E_0-d(\Psi\wedge T).
\]
Integrate along the fibers and apply Lemma~\ref{stmt:2.1}. The classical Gauss--Bonnet--Chern theorem \cite{5} gives $\int_M e(h)=\chi(M)$. Differentiating $\pi_*\Psi$ proves the first identity in \eqref{eq:3.2}. Subtracting $\int_\Sigma T\wedge E_0=\int_M(1-m_D)e(h)$ from \eqref{eq:1.1} proves the second. If $E=0$, the function $m_D$ is constant by connectedness and the second identity gives $m_D\chi(M)=0$.
\end{proof}
In particular the nonvanishing criterion requires no sign condition on $e(h)$. The individual integrals in \eqref{eq:1.1} depend in general on the chosen geometric data. The formula determines their sum even when $g$ has no extension across the zero section.

\subsection{Finite expressions}
The parameter integrations can be performed once in every even dimension.
\begin{proposition}\label{stmt:3.2}
With $0!!=1$ the two transgressions are
\begin{align}
\label{eq:3.3}\Psi&=-p\sum_{j=0}^{p-1}\binom{p-1}{j}\frac{(2j)!!}{(2j+1)!!}\mathfrak p(K,\Omega^{[p-1-j]},B^{[j]}),\\
\label{eq:3.4}T&=\sum_{i+j+k=p-1}\frac{(-1)^k p!(i+k)!(j+k)!}{i!j!k!(p+k)!}\mathfrak p(\theta,\Omega_0^{[i]},\Omega^{[j]},(\theta^2)^{[k]}).
\end{align}
The second sum is over nonnegative integers. Products of matrix forms use matrix multiplication and exterior multiplication.
\end{proposition}
\begin{proof}
In a frame ending in $\ell$, $K$ has entries only in the last row and column. The remaining arguments of $\mathfrak p(K,\ldots)$ can therefore be restricted to $\ell^\perp$. The connection $D-K$ preserves the splitting, its covariant exterior derivative of $K$ has zero tangent block, and $K^2=-B$. The required curvature block on the first path is $\Omega_\perp+(1-t^2)B_\perp$. Integration of $(1-t^2)^j$ gives \eqref{eq:3.3}. On the second path the curvature is $(1-t)\Omega_0+t\Omega-t(1-t)\theta^2$. The multinomial expansion and the integral of $t^{j+k}(1-t)^{i+k}$ give \eqref{eq:3.4}.
\end{proof}
\subsection{Choice of a reference metric}
A natural choice is possible for almost every degree of homogeneity. Here naturality means equivariance under orientation-preserving diffeomorphisms, with the tangent map acting on both $y$ and the arguments of $g$.
\begin{proposition}\label{stmt:3.3}
Fix an even dimension $m\ge2$ and $q\in\mathbb R$. There is an assignment to every positive $q$-homogeneous generalized Lagrange metric of a natural smooth top form with integral $\chi(M)$ if and only if $q\ne-2$.
\end{proposition}
\begin{proof}
Put $H=g(Y,Y)$. For $q\ne-2$, $H(x,ty)=t^{q+2}H(x,y)$ for $t>0$. Hence $H=1$ defines a smooth star-shaped bundle, oriented radially even for $q<-2$. The measure $d\sigma_{g,x}$ induced on its fibers by the vertical metric gives a natural Riemannian metric
\[
  h_x=\frac{\int_{\Sigma_x}g_{x,y}\,d\sigma_{g,x}}{\int_{\Sigma_x}d\sigma_{g,x}}.
\]
One may take $e(h)$, or use \eqref{eq:3.1} with $N$ induced by $\nabla^h$. For $q=-2$ take the round sphere and $g_{x,y}=h_x/h_x(y,y)$. Every orientation-preserving conformal automorphism preserves $g$. At any point a stereographic dilation fixing the point has differential $\lambda\Id$ with $\lambda>1$. An invariant top form would be multiplied there by $\lambda^m$, so it vanishes everywhere. This contradicts $\chi(S^m)=2$.
\end{proof}
\subsection{The surface formula}
For $m=2$, in the $h$ frame let $J$ be positive rotation by $\pi/2$, $\theta=\alpha J$, $v=A^{-1}\ell$ and $\eta=h(D_0v,Jv)$. Equations \eqref{eq:3.3}--\eqref{eq:3.4} give
\[
  \Psi=(\eta+\alpha)/(2\pi),\qquad T=-\alpha/(2\pi),\qquad E=E_0-d\alpha/(2\pi).
\]
For $g=e^{2\sigma(x,y)}h$ take $\Sigma=S_hM$ and $N_i^a=\Gamma^a{}_{ik}(h)y^k$. Then $v=y$ on $\Sigma$ and $\eta$ is the usual circle connection form. By \eqref{eq:2.1} the horizontal part of $\alpha$ is $*_h d^H\sigma$, where $d^H\sigma=(\delta_i\sigma)dx^i$. Its vertical part wedges to zero with $\eta$. Parallel transport preserves the circle measure, so averaging $d^H\sigma$ gives $d\bar \sigma$, the differential of the circle mean. Since $\int_{\Sigma_x}\eta=2\pi$, formula \eqref{eq:3.1} yields
\begin{equation}\label{eq:3.5}
  \mathcal E_D=e(h)-\frac1{2\pi}d(*_h d\bar \sigma)=\frac{K_h-\Delta_h\bar \sigma}{2\pi}dA_h,\qquad \Delta_h=\Div_h\nabla^h.
\end{equation}
This representative depends on the angular mean alone. A different dependence on direction occurs for the semibasic surface connections of Section 8.

\section{Four-dimensional fibers and cone metrics}
For $m=4$, $\mathfrak p(U,V)=\varepsilon_{ijkl}U^i{}_j\wedge V^k{}_l/(32\pi^2)$. In particular
\begin{equation}\label{eq:4.1}
  \Psi=-2\mathfrak p(K,\Omega)-\tfrac43\mathfrak p(K,B),\qquad T=\mathfrak p(\theta,\Omega+\Omega_0-\tfrac13\theta^2).
\end{equation}
Suppose first that the horizontal distribution is tangent to $\Sigma$. A subscript in parentheses denotes the vertical degree on $\Sigma$. There are three vertical directions and hence
\begin{equation}\label{eq:4.2}
  \begin{aligned} E_{(0)}&=\mathfrak p(R,R),&E_{(1)}&=2\mathfrak p(R,P),\\ E_{(2)}&=2\mathfrak p(R,S)+\mathfrak p(P,P),&E_{(3)}&=2\mathfrak p(P,S).\end{aligned}
\end{equation}
Only $\sum_{j=0}^3(\Psi_{(j)}+T_{(j)})\wedge E_{(3-j)}+T_{(3)}\wedge E_0$ contributes to \eqref{eq:3.1}. In particular
\begin{equation}\label{eq:4.3}
  dm_D=-2\pi_*\mathfrak p(P,S).
\end{equation}
If the distribution is not tangent to $\Sigma$, one must restrict the whole form $E$ before selecting its fiber degree. In that case the first identity in \eqref{eq:3.2} still applies.

\subsection{Scalar curvature of the link}
Assume the vertical metric on each punctured tangent space takes the form $dr^2+r^2q_x$ in ray coordinates, with $r$ positive and homogeneous of degree one, and $q_x$ a metric on the link $\Sigma_x=\{r=1\}$. In these coordinates $Y=r\partial_r$. The following calculation fixes the sign and normalization of the cone transgression in our conventions, cf.~\cite{7}.
\begin{proposition}\label{stmt:4.1}
On the link one has
\[
  \Psi|_{\Sigma_x}=\frac{\Scal(q_x)-2}{8\pi^2}\,dV_{q_x},\qquad m_D(x)=\frac{1}{8\pi^2}\int_{\Sigma_x}(\Scal(q_x)-2)\,dV_{q_x}.
\]
\end{proposition}
\begin{proof}
Use an oriented orthonormal frame ending in $\partial_r$. Write $w^1,w^2,w^3$ for the tangent coframe, so $dV_q=-w^1\wedge w^2\wedge w^3$. The cone connection has $Z^\alpha=w^\alpha$ and tangent curvature $\Omega_q^\alpha{}_\beta-w^\alpha\wedge w^\beta$ at $r=1$. For any tangent curvature matrix $U$,
\[
  \mathfrak p(K,U)=\frac1{8\pi^2}\sum_{\mathrm{cyc}}w^i\wedge U^j{}_k.
\]
For $U=\Omega_q$ the sum is $-\Scal(q)dV_q/2$, by the sum of the three sectional curvatures. For $U=B$ the sum is $-3dV_q$. Substitution in \eqref{eq:4.1} proves the assertion.
\end{proof}
Thus when $\chi(M)\ne0$, even a single link for which the integral of $\Scal(q_x)-2$ is nonzero prevents $E$ from vanishing everywhere on $\Sigma$.

\subsection{Round links and the two terms of the formula}
Let $r=|y|_h$, $u=y/r$, $u^\flat=h(u,\cdot)$, and consider
\begin{equation}\label{eq:4.4}
  g_a=u^\flat\otimes u^\flat+a^2(h-u^\flat\otimes u^\flat),\qquad N_i^j=\Gamma^j{}_{ik}(h)y^k,\quad \Sigma=S_hM.
\end{equation}
Here $a$ is positive. We allow dependence on $x$ only where stated. The energy $g_a(Y,Y)=r^2$ is unchanged. For $a\ne1$ the fiber Hessian symmetry fails. At $y=e_4$ in orthonormal coordinates, $\vp_1(g_a)_{14}=1-a^2$ while $\vp_4(g_a)_{11}=0$.

For a link of radius $a(x)$ the scalar curvature is $6/a^2$ and the volume is $2\pi^2a^3$. Proposition~\ref{stmt:4.1} and \eqref{eq:4.3} give
\begin{equation}\label{eq:4.5}
  m_D=\tfrac12a(3-a^2),\qquad \pi_*\mathfrak p(P,S)=-\tfrac34(1-a^2)\,da.
\end{equation}
In particular $P$ cannot vanish over a point at which $a\ne1$ and $da\ne0$.
\begin{theorem}\label{stmt:4.2}
For constant $a>0$, both skew deflections in \eqref{eq:4.4} vanish and
\begin{equation}\label{eq:4.6}
  \begin{aligned}\pi_*(\Psi\wedge E)&=a^2(2-a^2)\,e(h),\\ \pi_*\big(T\wedge(E+E_0)\big)&=(1-a^2)^2\,e(h).\end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
In the $h$ frame, $D_0=\pi^*\nabla^h$ and $\ell$ becomes $u$. Put
\[
  w=D_0u,\quad K_0=wu^\top-uw^\top,\quad W=w\wedge w^\top,\quad B_0=(\Omega_0u)u^\top-u(\Omega_0u)^\top.
\]
Parallel transport for $h$ preserves $g_a$, so the horizontal coefficients in \eqref{eq:2.1} are $\Gamma(h)$ and $\mathsf H=0$. The vertical metric is $dr^2+a^2r^2ds^2_{S^3}$. Its radial field satisfies $\nabla^vY=\Id$, so $f=0$. On a unit sphere the derivative of the radial unit vector along a tangent vector $v$ is $v$ in the cone metric. Transport by $A^{-1}$ sends this vector to $av$. The induced tangent connection is unchanged under constant rescaling. Consequently, on $\Sigma$,
\[
  D=D_0+(a-1)K_0,\qquad Z=aw,\qquad K=aK_0,\qquad B=a^2W.
\]
Using $D_0w=\Omega_0u$, one obtains $D_0K_0=B_0-2W$ and $K_0^2=-W$. Hence
\begin{equation}\label{eq:4.7}
  R=\Omega_0+(a-1)B_0,\qquad P=0,\qquad S=(1-a^2)W.
\end{equation}
Write $d\mu=dS/(2\pi^2)$ for the normalized round measure extended by the horizontal splitting, and put $U=\mathfrak p(K_0,\Omega_0)$, $V=\mathfrak p(\Omega_0,W)$. The needed contractions are
\begin{equation}\label{eq:4.8}
  \mathfrak p(K_0,W)=-\tfrac34d\mu,\qquad U\wedge V=-\tfrac18d\mu\wedge E_0.
\end{equation}
Indeed, at $u=e_4$ write $r_i=(\Omega_0)^i{}_4$, $t_i=(\Omega_0)^j{}_k$ for cyclic $(i,j,k)$ in $(1,2,3)$. Then
\[
  8\pi^2 U=\sum_i w^i\wedge t_i,\quad 8\pi^2 V=\sum_{\mathrm{cyc}}r_i\wedge w^j\wedge w^k,\quad 4\pi^2 E_0=\sum_i r_i\wedge t_i.
\]
Only matching indices survive multiplication and $dS=-w^1\wedge w^2\wedge w^3$, which gives the second contraction. The first is the tangent contraction in Proposition~\ref{stmt:4.1}.

The radial block in $R$ is multiplied by $a$. Each Pfaffian uses this block exactly once. Substituting \eqref{eq:4.7} into \eqref{eq:4.1} and \eqref{eq:4.2} gives all components that can contribute,
\[
  \begin{aligned} E_{(0)}&=aE_0,& E_{(2)}&=2a(1-a^2)V,\\ \Psi_{(1)}&=-2aU,& \Psi_{(3)}&=\tfrac12a(3-a^2)d\mu,\\ T_{(1)}&=2(a-1)U,&T_{(3)}&=\tfrac12(a-1)^2(a+2)d\mu.\end{aligned}
\]
By \eqref{eq:4.8}, $\Psi_{(1)}\wedge E_{(2)}=\tfrac12a^2(1-a^2)d\mu\wedge E_0$. Adding $\Psi_{(3)}\wedge E_{(0)}$ gives the first identity. For the second, the coefficient of $d\mu\wedge E_0$ is
\[
  -\tfrac12a(a-1)(1-a^2)+\tfrac12(a-1)^2(a+2)(a+1)=(1-a^2)^2.
\]
This proves \eqref{eq:4.6} after fiber integration.
\end{proof}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=.94\linewidth,height=5.8cm,xmin=.25,xmax=1.75,ymin=-3,ymax=4,
ytick distance=1,xtick={.25,.5,.75,1,1.414214,1.732051},
xticklabels={$0.25$,$0.5$,$0.75$,$1$,$\sqrt2$,$\sqrt3$},
xlabel={$a$},ymajorgrids,grid style={gray!22},axis line style={gray!40},
legend style={at={(.5,1.04)},anchor=south,draw=none,column sep=1em},legend columns=3,
domain=.25:1.732051,samples=101,font=\small]
\addplot[teal!85!black,very thick,no marks] {x^2*(2-x^2)};
\addlegendentry{$a^2(2-a^2)$}
\addplot[orange!80!black,very thick,dashed,no marks] {(1-x^2)^2};
\addlegendentry{$(1-a^2)^2$}
\addplot[violet,very thick,dotted,no marks] {x*(3-x^2)/2};
\addlegendentry{$a(3-a^2)/2$}
\foreach \x in {1,1.414214,1.732051}{
 \edef\temp{\noexpand\draw[gray,densely dotted] (axis cs:\x,-3)--(axis cs:\x,4);}\temp}
\addplot[only marks,mark=*,mark size=1.7pt,black] coordinates {(1,0)(1.414214,0)(1.732051,0)};
\end{axis}
\end{tikzpicture}
\caption{The solid and dashed curves give the two coefficients in \eqref{eq:4.6}. The first vanishes at $a=\sqrt2$. The dotted curve is the angular integral $m_D$, which vanishes at $a=\sqrt3$.}
\end{figure}
On the round $S^4$ the two integrals in \eqref{eq:1.1} are respectively $0$ and $2$ at $a=\sqrt2$, and $-6$ and $8$ at $a=\sqrt3$. The latter case also shows that $m_D=0$ does not imply $E=0$, since $E_{(0)}=aE_0$. These distinctions persist with $F=f=0$.

\section{Conformal metrics and the vertical field equation}
Consider the positive definite version of the ansatz in \cite[(A1)--(A2)]{15},
\begin{equation}\label{eq:5.1}
  g=e^{2\sigma(x,y)}h,\qquad N_i^a=\Gamma^a{}_{ik}(h)y^k,\qquad \Sigma=S_hM.
\end{equation}
Assume $\sigma$ is radially constant in an annulus about $\Sigma$. This is a local hypothesis in the velocity variable. One can cut off $\sigma$ away from the annulus to obtain smooth data near the zero section. We use $y_i=h_{ij}y^j$. The horizontal and vertical Christoffel formulas \eqref{eq:2.1} give
\[
  F_{ij}=e^{2\sigma}(y_i\delta_j\sigma-y_j\delta_i\sigma),\qquad f_{ij}=e^{2\sigma}(y_i\vp_j\sigma-y_j\vp_i\sigma).
\]
On each unit sphere write $q=\nabla_{S^3}\sigma$ and take the mean with respect to the round probability measure $d\mu$. With $|f|_g^2=\tfrac12g^{ik}g^{jl}f_{ij}f_{kl}$ we have
\[
  b(x)=\av{|f|_g^2}_x=\int_{\Sigma_x}|q|_h^2\,d\mu.
\]
\begin{theorem}\label{stmt:5.1}
In dimension four the data \eqref{eq:5.1} satisfy
\begin{equation}\label{eq:5.2}
  T|_{\Sigma_x}=\tfrac12|f|_g^2\,d\mu,\qquad m_D=1-\tfrac12 b,\qquad db=4\pi_*\mathfrak p(P,S),
\end{equation}
\begin{equation}\label{eq:5.3}
  \chi(M)=\int_\Sigma(\Psi+T)\wedge E+\tfrac12\int_M b\,e(h).
\end{equation}
If $\chi(M)\ne 0$ and $E=0$ on $\Sigma$, then $b(x)=2$ at every $x$.
\end{theorem}
\begin{proof}
Use $A=e^{-\sigma}\Id$ and work on one unit sphere in the $h$ frame. Here $u=y$, $w=du$ and the scalar part of the vertical Christoffel matrix cancels the derivative of $A$. For $v\perp u$,
\[
  \theta(v)=vq^\top-qv^\top,\qquad \theta u=0,\quad Z=w,\quad Su=\theta\wedge w=w\wedge d_{S^3}\sigma.
\]
The last equality follows by applying $D^2$ to $u$. Both $\theta$ and $\theta^2$ are supported in the tangent block, so $\mathfrak p(\theta,\theta^2)=0$. Take $u=e_4$, $q=|q|e_3$. The independent entries of $\theta$ are $\theta^1{}_3=|q|w^1$, $\theta^2{}_3=|q|w^2$. The radial entries of $S$ are $S^i{}_4=|q|w^i\wedge w^3$. The two surviving pairings in \eqref{eq:4.1} give
\[
  \mathfrak p(\theta,S)=-\frac{|q|^2}{4\pi^2}w^1\wedge w^2\wedge w^3=\tfrac12|q|^2d\mu.
\]
Now apply Lemma~\ref{stmt:2.1}, \eqref{eq:4.3} and Theorem~\ref{stmt:3.1}.
\end{proof}
\begin{example}\label{stmt:5.2}
On a product of two oriented Riemannian surfaces with product metric, let $t$ be the squared length of the projection of $u$ to the first factor and take $\sigma=c(x)(t-1/2)$. In polar coordinates on the two planes the round measure projects to uniform probability measure on $[0,1]$. Since $|\nabla_{S^3}t|^2=4t(1-t)$, one obtains
\[
  b=\tfrac23c^2,\qquad m_D=1-\tfrac13c^2,\qquad \pi_*\mathfrak p(P,S)=\tfrac13 c\,dc.
\]
On $S^2\times S^2$ any choice with $c^2\ne3$ somewhere forces $E$ to be nonzero somewhere.
\end{example}

\subsection{A conditional rigidity result}
Let $s_v$ denote the scalar curvature of the four-dimensional vertical metric. Applying the conformal scalar curvature identity to the Euclidean metric on $T_xM$ gives at $r=1$
\begin{equation}\label{eq:5.4}
  e^{2\sigma}s_v=-6(\Delta_{S^3}\sigma+|q|^2),\qquad \av{e^{2\sigma}s_v}_x=-6b(x).
\end{equation}
This agrees with the vertical contraction in \cite[(1.5)]{15}. Impose now the vertical equation in \cite[(1.6)]{15}, writing $T^V$ for its source,
\[
  \Ric^v-\tfrac12s_v g=\kappa T^V.
\]
The trace is $-s_v=\kappa\tr_g T^V$. By \eqref{eq:5.4},
\begin{equation}\label{eq:5.5}
  \kappa\av{\tr_h T^V}_x=6b(x)=12(1-m_D(x)).
\end{equation}
Thus the second term on the right in \eqref{eq:5.3} equals $\frac{\kappa}{12}\int_M\av{\tr_h T^V}_x e(h)$. This computes the part involving $T\wedge E_0$. The term involving $T\wedge E$ remains in the first integral of \eqref{eq:5.3}.
\begin{corollary}\label{stmt:5.3}
If the vertical source has zero mean $h$-trace on every fiber, $g$ is the pullback of a Riemannian metric $\widetilde h$ near $\Sigma$. If in addition the horizontal Einstein equation holds with pure trace source, then $\chi(M)\ge0$, with equality only if $\widetilde h$ is flat.
\end{corollary}
\begin{proof}
Equation \eqref{eq:5.5} implies $b=0$, hence $q=0$ by positivity and smoothness. The fibers are connected and $\sigma$ is radially constant near $\Sigma$, so there $\sigma$ descends to a function $v$ on $M$. Now $\widetilde h=e^{2v}h$ and \eqref{eq:2.1} reduces to the pullback of its Levi-Civita connection. The horizontal equation becomes $\Ric-\tfrac12s\widetilde h=\kappa T^H$. With full contraction norms for four-index tensors and trace-free part denoted by a circle, the curvature decomposition gives
\[
  32\pi^2\chi(M)=\int_M\left(|W|^2-2\kappa^2|(T^H)^\circ|^2+\tfrac{\kappa^2}6(\tr T^H)^2\right)dV_{\widetilde h}.
\]
Indeed $|\mathrm{Rm}|^2-4|\Ric|^2+s^2=|W|^2-2|\Ric^\circ|^2+s^2/6$. Under the pure trace hypothesis $\Ric^\circ=0$. Equality forces both $W$ and $s$ to vanish.
\end{proof}
For example, $S^2\times M_j$, where $M_j$ is a closed oriented surface of genus $j\ge2$, has Euler characteristic $4-4j<0$. The hypotheses of Corollary~\ref{stmt:5.3} cannot hold there simultaneously.

\section{Vertical curvature and almost complex structures}
We continue in real dimension four. In this section all derivatives on a punctured tangent space $V_x=T_xM\setminus\{0\}$ are taken with $x$ fixed. The sign of $f\wedge f$ refers to the given orientation on $T_xM$. In particular $f\wedge f>0$ means that $f$ is nondegenerate and induces the given orientation. The condition is independent of the horizontal distribution.

\subsection{Homotheties and the vertical Euler form}
Write $\nabla^v$ for the vertical Levi-Civita connection and $\alpha=g(Y,\cdot)$. By torsion freeness and \eqref{eq:2.3},
\begin{equation}\label{eq:6.1}
  d_v\alpha=-2f,\qquad f(X,Z)=\tfrac12\big(g(X,\nabla^v_Z Y)-g(Z,\nabla^v_X Y)\big).
\end{equation}
Suppose $g_{x,ty}=g_{x,y}$ for $t>0$. As a metric on $V_x$, $g$ satisfies $\delta_t^*g=t^2g$ under $\delta_t(y)=ty$. Thus $\mathcal L_Yg=2g$. Setting $K_v=\nabla^vY-\Id$ gives
\begin{equation}\label{eq:6.2}
  K_v^*=-K_v,\qquad f(X,Z)=g(X,K_v Z),\qquad (\nabla^v_X K_v)Z=S(X,Y)Z.
\end{equation}
For the last identity use invariance of $\nabla^v$ under constant rescaling. Expanding $(\mathcal L_Y\nabla^v)_X Z$ gives $S(Y,X)Z+(\nabla^v_X\mathsf V)Z=0$.
\begin{lemma}\label{stmt:6.1}
For a degree-zero metric and $A_x=\{1\le|y|_h\le b\}$, $b>1$, one has
\begin{equation}\label{eq:6.3}
  \int_{A_x}\big(|W^v|^2+\tfrac16s_v^2\big)\,dV_g=2\int_{A_x}|(\Ric^v)^\circ|^2\,dV_g.
\end{equation}
In particular the vertical metric on $V_x$ is Einstein if and only if it is flat.
\end{lemma}
\begin{proof}
Restrict $d\Psi=-E$ to $V_x$. The dilation $\delta_b$ carries one boundary sphere to the other. The linear map $b^{-1}d\delta_b$ on tangent spaces is an isometry covering this dilation, intertwines the connections, and takes the unit radial section to the unit radial section. Thus the restrictions of $\Psi$ correspond. The induced boundary orientations are opposite, so Stokes' theorem gives $\int_{A_x}E=0$. On $V_x$, $E$ is the Riemannian Euler form of the vertical metric. Its four-dimensional curvature decomposition gives \eqref{eq:6.3}. If $(\Ric^v)^\circ=0$, both $W^v$ and $s_v$ vanish, hence so does the full curvature. Dilations cover $V_x$ by such annuli.
\end{proof}
\subsection{A characterization by the rank of the deflection}
\begin{theorem}\label{stmt:6.2}
For a closed connected oriented four-manifold $M$ the following are equivalent.
\begin{enumerate}
\item[(i)] $M$ admits an almost complex structure inducing its orientation.
\item[(ii)] There exists a positive degree-zero generalized Lagrange metric with $S=0$ and $f\wedge f>0$ everywhere on $T^\circ M$.
\item[(iii)] There exists such a degree-zero metric with Einstein vertical metrics and $f\wedge f>0$ everywhere on $T^\circ M$.
\end{enumerate}
For every vertically flat degree-zero metric, including those with degenerate $f$, the angular integral on $\{g(Y,Y)=1\}$ equals one.
\end{theorem}
\begin{proof}
Lemma~\ref{stmt:6.1} identifies (ii) and (iii). Assume first that $S=0$. Each $V_x$ is simply connected. The parallel vector fields on it form an oriented Euclidean four-space $\mathcal B_x$ under evaluation. These spaces form a smooth bundle $\mathcal B$ on $M$. Indeed, local choices of a nonzero initial vector $y_0(x)$ and an orthonormal frame there give local trivializations by parallel transport, with smooth dependence on initial data and path independence.

Let $G_y:T_y V_x\to\mathcal B_x$ be inverse evaluation. By \eqref{eq:6.2} the skew operator $B_x=G_yK_v G_y^{-1}$ is independent of $y$. Consider the map
\[
  \Phi_x(y)=G_yY_y,\qquad d\Phi_x(v)=G_y(\Id+K_v)v.
\]
The derivative formula follows by differentiating components in a parallel frame. A real skew operator has imaginary eigenvalues in conjugate pairs, so $\det(\Id+K_v)>0$. Also $|\Phi_x(y)|=|y|_{g_y}$. The level $|y|_{g_y}=1$ is a radial graph by degree-zero homogeneity. The restriction of $\Phi_x$ to this level is an orientation-preserving local diffeomorphism to $S(\mathcal B_x)$, since it preserves the defining radial function. Its domain is compact and connected and its target is a simply connected three-sphere. It is therefore a diffeomorphism. In the parallel frame the angular form is the pullback of normalized sphere volume by this restriction, proving the last assertion.

Radial identification now gives an oriented smooth sphere bundle isomorphism $S_h(TM)\simeq S(\mathcal B)$. By Hatcher's theorem \cite{10}, the inclusion $\mathrm{SO}(4)\to\mathrm{Diff}^+(S^3)$ is a homotopy equivalence. Passing to classifying spaces shows that $TM$ and $\mathcal B$ are isomorphic as oriented vector bundles. A smooth isomorphism can be chosen. If $f\wedge f>0$, then $B$ is invertible and
\[
  J_{\mathcal B}=B(-B^2)^{-1/2}
\]
is an orthogonal complex structure. In the two orthogonal rotation planes of $B$ the product of the signed rotation rates has the sign of $f\wedge f$. Thus $J_{\mathcal B}$ has the prescribed orientation. Transporting it to $TM$ proves (i).

Conversely, choose an almost complex structure $J$ as in (i) and a $J$-Hermitian metric $h$. For $\lambda\in\mathbb R\setminus\{0\}$ put
\begin{equation}\label{eq:6.4}
  \phi_x(y)=\exp\big(\lambda\log |y|_h\,J_x\big)y,\qquad g_{x,y}(v,w)=h_x(d_y\phi_x\,v,d_y\phi_x\,w).
\end{equation}
The map preserves $|y|_h$, has inverse obtained by changing $\lambda$ to $-\lambda$, and commutes with dilation up to a constant rotation and scaling. It is orientation preserving by the path from $0$ to $\lambda$. Hence $g$ has degree zero and is vertically flat. In the Euclidean coordinate $z=\phi_x(y)$ the radial field becomes $z+\lambda J_xz$, so $K_v$ becomes $\lambda J_x$. This gives $f\wedge f>0$. In fact $g(Y,Y)=(1+\lambda^2)|y|_h^2$, so the absolute energy in this example is regular.
\end{proof}
The proof separates the two roles of vertical geometry. The annular Euler identity turns the Einstein condition into flatness. The parallel trivializations and the topology of three-sphere bundles then transfer the complex structure to the base. In particular, if $\chi(M)\ne0$ and $g$ has degree zero and is vertically Einstein, Theorem~\ref{stmt:3.1} implies $E\not\equiv0$ on the energy sphere, independently of $N$.

\subsection{An obstruction without vertical flatness}
Return to an arbitrary positive $g$, with no homogeneity assumption. On $S_hM$ write $f^\pm=(f\pm *_h f)/2$ and let $\tau(M)$ denote the signature. The argument below applies to any section of $\pi^*\Lambda^2 T^*M$ with nowhere zero self-dual part.
\begin{theorem}\label{stmt:6.3}
If $f^+$ is nowhere zero on $S_hM$, there are a class $c\in H^2(M;\mathbb Z)$ and an integer $k$ such that
\begin{equation}\label{eq:6.5}
  c\bmod 2=w_2(TM),\qquad \av{c^2,[M]}=3\tau(M)+(2+4k)\chi(M).
\end{equation}
Here $k$ is the fiber degree of a lift of the normalized self-dual form. If $k=0$, $M$ has a compatible almost complex structure.
\end{theorem}
\begin{proof}
A unit self-dual form determines an orthogonal positive complex structure after scaling the form to norm $\sqrt2$. On $S_hM$ this gives an integral lift of $\pi^*w_2(TM)$ by the first Chern class. The Gysin sequence of the three-sphere bundle gives an isomorphism on $H^2$ by pullback, both over $\mathbb Z$ and over $\mathbb Z/2$. Consequently $w_2(TM)$ admits an integral lift. Choose a $\mathrm{Spin}^c$ structure and its positive rank-two complex spinor bundle $W^+$. We use the standard identification $\mathbb P(W^+)=S(\Lambda^+T^*M)$ and the fiberwise Hopf projection \cite[pp.~6--7]{16}. For the relation with the second Chern class see also \cite[p.~12]{17}.

The normalized $f^+$ determines a line subbundle $L\subset\pi^* W^+$. The same isomorphism on $H^2$ gives $L\simeq\pi^* L_0$. Set $W=W^+\otimes L_0^{-1}$ and $c=c_1(W)$. A trivialization of the resulting trivial line in $\pi^* W$ yields a unit section and hence a map $s:S_hM\to S(W)$ over $M$. Its degree on the fibers is a constant integer $k$. Changing the unit section in this line multiplies it by a map to $S^1$, null-homotopic on each three-sphere.

Extend $s$ radially to the disk bundles, sending the zero section to zero. This continuous map of pairs pulls the target Thom class back to $k$ times the source Thom class, as follows by restriction to a fiber. Restricting to the zero section gives $c_2(W)=e(W_{\mathbb R})=k\,e(TM)$. Twisting by a line preserves the adjoint bundle, so $\mathfrak{su}(W)\simeq\Lambda^+T^*M$ and $c\bmod 2=w_2(TM)$. The splitting principle gives
\[
  c^2-4c_2(W)=p_1(\mathfrak{su}(W))=p_1(\Lambda^+T^*M)=p_1(TM)+2e(TM).
\]
Indeed, the first expression is the square of the difference of the two Chern roots. For oriented real two-plane summands with Euler classes $x,y$, the self-dual representation has nontrivial weight $x+y$. Evaluation and the signature theorem \cite{13} yield \eqref{eq:6.5}. When $k=0$, $c_2(W)=0$ is the vanishing of the only obstruction to a unit section of $W$ over a four-dimensional base. Its projectivization supplies the required complex structure.
\end{proof}
\begin{corollary}\label{stmt:6.4}
On any closed oriented rational homology four-sphere and for every $h$, there exists $(x,y)\in S_hM$ with $\operatorname{rank}f_{x,y}\le2$.
\end{corollary}
\begin{proof}
The square of an integral degree-two class evaluates to zero, $\chi=2$ and $\tau=0$. Equation \eqref{eq:6.5} would imply $0=4+8k$. Thus $f^+$ vanishes somewhere. Reversing the orientation gives a zero of $f^-$. The connected sphere bundle contains a point where $|f^+|_h^2-|f^-|_h^2=0$, and this difference is the coefficient of $f\wedge f$ in the $h$ volume form.
\end{proof}
One cannot generally force a zero of $f$ itself. The skew endomorphism bundle has rank six over a four-manifold. A transverse section $B$ is therefore nowhere zero. Replacing $\lambda J_x$ in \eqref{eq:6.4} by $B_x$ gives a degree-zero vertically flat metric with $K_v$ conjugate to $B_x$. Its $f$ is nowhere zero.

\subsection{A formulation by contact structures}
For degree-zero $g$, put $r=|y|_{g_y}$ and use ray coordinates $(r,u)$ with $u=y/r$. Let $\beta_x$ be the restriction of $\alpha=g(Y,\cdot)$ to $\Sigma_x=\{r=1\}$. Homogeneity, $\alpha(Y)=r^2$ and \eqref{eq:6.1} yield
\begin{equation}\label{eq:6.6}
  \begin{gathered} \alpha=r\,dr+r^2\beta_x,\qquad f=-r\,dr\wedge\beta_x-\tfrac12r^2d_{\Sigma_x}\beta_x,\\ f\wedge f=r^3dr\wedge\beta_x\wedge d_{\Sigma_x}\beta_x.\end{gathered}
\end{equation}
The condition $f\wedge f>0$ is thus equivalent to a smooth family of positive contact forms on the direction spheres. Conversely, for any such family on $S_hM$, extend $\beta_x$ and the round angular metric $h_{\mathrm{ang}}$ along rays. Taking $r=|y|_h$, the vertical metric
\begin{equation}\label{eq:6.7}
  g=(dr+r\beta_x)^2+r^2h_{\mathrm{ang}}
\end{equation}
is positive, has degree-zero Cartesian coefficients, and realizes \eqref{eq:6.6}. The square here is a symmetric tensor product.
\begin{proposition}\label{stmt:6.5}
If $f\wedge f>0$ for a degree-zero metric and at least one of its contact structures is tight, then $M$ admits a compatible almost complex structure.
\end{proposition}
\begin{proof}
Identify that fiber with the round sphere by radial projection. Interpolate the positive homogeneous radius to $|y|_h$ on this fiber, keeping $\beta_x$ in ray coordinates. Formula \eqref{eq:6.6} gives a homotopy through nondegenerate forms. By Eliashberg's theorem \cite[Theorem 2.1.1]{8}, a positive tight contact structure on $S^3$ is isotopic to the standard one. Lift this isotopy to contact forms and rescale the endpoint to the standard form or its negative. For $\beta_x=h(Ju,du)$, the form $r^2\beta_x=h(Jy,dy)$ has constant nondegenerate exterior derivative. Thus the normalized self-dual component on this fiber is homotopic to a constant map. The Hopf projection induces an isomorphism on $\pi_3$, so the integer in Theorem~\ref{stmt:6.3} is zero.
\end{proof}
\begin{question}\label{stmt:6.6}
Does the existence of a smooth family of positive contact forms on the oriented fibers of $S_hM\to M$ imply that $M$ admits a compatible almost complex structure?
\end{question}
By \eqref{eq:6.7} this asks precisely whether one can drop the curvature hypothesis from Theorem~\ref{stmt:6.2}(ii). A counterexample would require overtwisted structures on every fiber. A test case is $\overline{\mathbb{CP}}^2$, with $\chi=3$, $\tau=-1$ and negative definite intersection form. The almost complex identity would require $c^2[M]=3$, which is impossible. For the weaker condition, three times a generator is a characteristic class and together with $k=-1$ satisfies \eqref{eq:6.5}, since $-9=3-12$. This numerical test supplies no family of contact forms.

\section{Comparison with semibasic connections}
There is a second way to make the correction visible. Replace the full metric connection by a semibasic connection, whose matrix in a base frame is $\Gamma_i(x,y)dx^i$. This removes the vertical curvature but introduces a discrepancy between the covariant derivatives of $Y$ and of $g(Y,\cdot)$. Both the discrepancy and the connection transgression matter even in dimension two. We give the formula in even dimension $m=2p$ and use a hat to distinguish this connection from \eqref{eq:2.1}.

\subsection{An alternating formula}
Let $\Dhat$ be semibasic, $\Ohat=\Dhat^2$, $D_*=\pi^*\nabla^h$, $\vartheta=\Dhat-D_*$. Put
\[
  \begin{gathered}\lambda=g(Y,\cdot),\quad H=\lambda(Y),\quad U=\Dhat Y,\quad V=\Dhat \lambda,\\ L^i{}_j=(U^i\lambda_j-Y^iV_j)/H,\qquad B^i{}_j=U^i\wedge V_j/H.\end{gathered}
\]
Here $V$ uses the dual connection and $L,B$ are local to this section and the next. Define the unnormalized double alternation
\[
  \Alt(C_1,\ldots,C_m)=\sum_{\sigma,\rho\in\mathfrak S_m}\operatorname{sgn}(\sigma)\operatorname{sgn}(\rho)\bigwedge_{a=1}^m(C_a)^{\sigma(a)}{}_{\rho(a)}.
\]
The two determinant factors cancel under changes of frame.
\begin{theorem}\label{stmt:7.1}
For every star-shaped $\Sigma$ define
\begin{equation}\label{eq:7.1}
  \Phi=\Alt(\vartheta,\Ohat^{[m-1]})-\tfrac12\sum_{j=1}^m\binom mj\Alt(L,B^{[j-1]},\Ohat^{[m-j]}),
\end{equation}
\[
  \Ehat(g,\Dhat)=\frac{\pi_*\Phi}{(2\pi)^m m!}.
\]
Then $\int_M\Ehat(g,\Dhat)=\chi(M)$. For fixed $g,\Sigma,\Dhat$, the density is independent of the pullback reference connection $D_*$. At fixed $\Dhat,\Sigma$ it depends on $g$ only through $\lambda$.
\end{theorem}
\begin{proof}
We detail the reduction to ordinary matrix forms since it determines which terms survive without a Hessian hypothesis. Use the exterior algebra $\Lambda^*\mathcal V^*$ with the even--odd grading. Write $\epsilon$ and $\iota$ for exterior and interior multiplication and $C^\natural=-C^i{}_j\epsilon_j\iota_i$ for the induced action. With exterior form factors written first and the graded product understood, put
\[
  c=\epsilon(\lambda)-\iota_Y,\quad \mathrm X=\epsilon(V)-\iota_U,\quad \mathcal A_t=\Dhat^\natural+tc,\quad \mathcal A_t^2=\Ohat^\natural+t\mathrm X-t^2H.
\]
Use the superconnection transgression of \cite{12,9}. With $D_s=D_*+s\vartheta$ let
\[
  \begin{aligned}\mathcal B&=\int_0^\infty[\Str(c\exp(\mathcal A_t^2))]_{2m-1}\,dt,\\\mathcal C&=\int_0^1[\Str(\vartheta^\natural\exp((D_s^2)^\natural))]_{2m-1}\,ds.\end{aligned}
\]
Brackets select the indicated form degree. Differentiating the exponential under the supertrace gives $\partial_t\Str(\exp(\mathcal A_t^2))=d\Str(c\exp(\mathcal A_t^2))$. The analogous formula for $D_s$ shows $d(\mathcal B+\mathcal C)=0$, since the reference curvature comes from $M$ and has no term of degree $2m$ in its exponential. This argument also applies on a cylinder joining $(g,\Dhat)$ to $(h,D_*)$ by convex interpolation, with ordinary differentiation in the new parameter direction. The positive function $H$ has a uniform positive lower bound there, so all Gaussian integrals and their derivatives converge. Stokes' theorem gives equality of the integrals at the two ends.

At the Riemannian end move $\Sigma$ radially to $S_hM$ by the same closed-form argument. There $\mathcal C=0$. In a normal oriented frame with $Y=e_1$ the vertical degree requires exactly $m-1$ factors $\mathrm X$. Expanding $\mathrm X=\sum_{i>1}dy^i(\epsilon_i-\iota_i)$ at the point, the product with $c$ contains all $m$ distinct generators $\epsilon_i-\iota_i$. Pairing the remaining indices with the skew curvature factors gives
\[
  \Str\big(c\mathrm X^{m-1}(\Omega_h^\natural)^p\big)=(m-1)!\,2^p p!\,\Pf(\Omega_h)\wedge dS.
\]
Indeed the permutations of the vertical indices give $(m-1)!$ identical terms and the signed curvature pairings give $2^p p!\,\Pf(\Omega_h)$. Multiplication by the exponential coefficients and by $\int_0^\infty t^{2p-1}e^{-t^2}\,dt=(p-1)!/2$ gives $\pi_*\mathcal B=(2\pi)^m e(h)$.

To evaluate the other end, the supertrace of a monomial in fewer than $2m$ exterior and interior multiplications vanishes. This follows by normal ordering and cancellation between basis elements differing by an unused index. At degree $2m$ contractions from anticommutation can therefore be discarded. In particular $\Str(C_1^\natural\cdots C_m^\natural)=\Alt(C_1,\ldots,C_m)$. For $c\mathrm X^{2j-1}$ the terms that contribute have equal numbers of both kinds of generators. If $c$ supplies an exterior multiplication, choose $j$ interior multiplications among the remaining $2j-1$ positions, and do the reverse for the other part of $c$. Moving two factors of $\mathrm X$ past each other gives two cancelling signs from the one-forms and the generators. Pairing the first factor with $c$ and the remaining factors in exterior--interior pairs gives
\[
  \Str\left(c\mathrm X^{2j-1}(\Ohat^\natural)^{m-j}\right)=-\binom{2j-1}{j}H^j\Alt(L,B^{[j-1]},\Ohat^{[m-j]}).
\]
The coefficient from the Gaussian moment and exponential expansion is $(j-1)!/(2H^j(2j-1)!(m-j)!)$. This proves the sum in \eqref{eq:7.1} after multiplication by $m!$.

Finally $\vartheta$ has no vertical factors. To fill the $m-1$ vertical directions in $\mathcal C$ one must use only mixed curvature, which scales by $s$ along $D_s$. Thus $\int_0^1s^{m-1}ds=1/m$ supplies the first term in \eqref{eq:7.1} after fiber integration. A change of reference adds a term with one base matrix and $m-1$ fiber differentials of connection coefficients. On each closed fiber its integral vanishes since a wedge of a positive number of exact one-forms is exact. The dependence on $\lambda$ follows directly from \eqref{eq:7.1}.
\end{proof}
If $N^i_j=\Gamma^i{}_{kj}y^k$, if $\Dhat$ is horizontally metric, and if $\Sigma=\{H=1\}$, then the horizontal distribution is tangent to $\Sigma$. Here $U,V$ are vertical one-forms in this splitting. Write $\Ohat=\widehat R+\widehat P$. Vertical degree in the $j$th summand of \eqref{eq:7.1} requires $m-2j$ mixed factors, hence $j\le p$. For $m=4$ the result on $\Sigma$ is
\begin{equation}\label{eq:7.2}
  \Phi=\Alt(\vartheta,\widehat P,\widehat P,\widehat P)-6\Alt(L,\widehat R,\widehat P,\widehat P)-3\Alt(L,B,\widehat R,\widehat R).
\end{equation}
For a Finsler fundamental tensor and the Chern connection one also has $V=gU$ by the radial contraction of the Cartan tensor \cite{2}. This recovers the degree restriction in \cite[Lemma 3, preprint]{9}. It may fail for a regular Lagrangian of general growth.

\subsection{A magnetic Lagrangian with a nonzero cubic term}
In rank two put $W=V-gU$. Expanding \eqref{eq:7.1} gives $\Phi=\omega_1+\omega_3+\omega_{\mathrm{tr}}$, with
\begin{align}
\omega_1&=-\Alt(L,\Ohat),\qquad \omega_{\mathrm{tr}}=\Alt(\vartheta,\Ohat),\notag\\
\label{eq:7.3}\omega_3&=-H^{-2}W_1\wedge W_2\wedge(Y^1U^2-Y^2U^1).
\end{align}
For the second identity expand $-\Alt(L,B)/2$ in a $g$-orthonormal frame aligned with $Y$. The two terms containing $V-gU$ remain after the repeated one-forms cancel. The determinant factors of $W_1\wedge W_2$ and $Y^1U^2-Y^2U^1$ cancel in arbitrary frames.

Let $(M,h)$ be an oriented Riemannian surface, $s=|y|_h^2$, and take
\[
  \mathscr L=s+\tfrac12s^2+\beta_x(y),\qquad d\beta=4\lambda_0\,dA_h,\qquad \Sigma=\{s=1\}.
\]
Take $g=\tfrac12\partial_y^2\mathscr L$ and use the horizontal part of \eqref{eq:2.1} as $\Dhat$, with
\[
  G^i=\tfrac14g^{ij}(y^k\mathscr L_{x^ky^j}-\mathscr L_{x^j}),\qquad N_k^i=\vp_kG^i.
\]
The magnetic contribution to $G$ is $(\lambda_0/(1+s))Jy$, where $J$ is the positive quarter turn. On $\Sigma$ use the frame $e_1=y,e_2=Jy$, its semibasic coframe $\alpha,\eta$ and the angle form $\tau$ given by $D_*e_1=e_2\tau$. Here $g=\operatorname{diag}(4,2)$. Substituting $N$ into \eqref{eq:2.1} gives
\[
  \vartheta=\lambda_0(B_1\alpha+B_2\eta),\quad B_1=\begin{pmatrix}0&3/8\\-3/4&0\end{pmatrix},\qquad B_2=\begin{pmatrix}3/8&0\\0&1/4\end{pmatrix}.
\]
In particular $U=(3\lambda_0\eta/8,\tau-3\lambda_0\alpha/4)^\top$ and $W=(-3\lambda_0\eta,2\tau)^\top$. With $d\lambda_0=\lambda_1\alpha+\lambda_2\eta$, the equations $d\alpha=\tau\wedge\eta$, $d\eta=-\tau\wedge\alpha$, $d\tau=-K_h\alpha\wedge\eta$ give
\[
  \begin{aligned}\Ohat&=\lambda_0\tau\wedge\big(([J,B_1]-B_2)\alpha+(B_1+[J,B_2])\eta\big)\\ &\qquad+(-K_hJ+\lambda_1B_2-\lambda_2B_1+\lambda_0^2[B_1,B_2])\alpha\wedge\eta.\end{aligned}
\]
Using $\Alt(A,B)=\tr A\wedge\tr B-\tr(A\wedge B)$ in \eqref{eq:7.3}, with $\nu=\alpha\wedge\eta\wedge\tau$, gives
\[
  \omega_1=(2K_h+\tfrac98\lambda_0^2-\tfrac98\lambda_2)\nu,\qquad \omega_3=-\tfrac9{32}\lambda_0^2\nu,\qquad \omega_{\mathrm{tr}}=-\tfrac{27}{32}\lambda_0^2\nu.
\]
The $\lambda_2$ term averages to zero on every circle. On the flat torus $(\mathbb R/2\pi\mathbb Z)^2$ take $\beta=4\sin x^1\,dx^2$. Then $\int_M\lambda_0^2\,dA_h=2\pi^2$ and the respective integrals divided by $8\pi^2$ are
\[
  9\pi/16,\qquad -9\pi/64,\qquad -27\pi/64.
\]
Omitting the cubic term changes the total from $0$ to $9\pi/64$.

\section{Prescribing representatives of the Euler class}
In \eqref{eq:7.1} a variation of $g$ that fixes $g(Y,\cdot)$ has no effect if $\Dhat$ is fixed. We now vary the connection along with the metric, while keeping this covector fixed. Both constructions below are for the semibasic formula, distinct from \eqref{eq:3.1}.

\subsection{An exact prescription on Finsler surfaces}
Let $F_0$ be a strongly convex Finsler structure on a closed oriented surface, let $h$ denote its fundamental tensor and let $SM=\{F_0=1\}$. In the oriented $h$-orthonormal frame with $e_1=Y$, write $\alpha,\eta$ for the semibasic coframe. With the convention that columns are derivatives of frame vectors, the Chern connection and its structure equations are \cite{2}
\[
  \omega_h=\begin{pmatrix}0&-\tau\\\tau&-I\tau\end{pmatrix},\qquad d\alpha=\tau\wedge\eta,\quad d\eta=-\tau\wedge\alpha+I\tau\wedge\eta.
\]
Here $I$ is the Cartan scalar. Write $d\tau=-K\alpha\wedge\eta+J_0\eta\wedge\tau$, using $d^2\alpha=0$. The frame $X,H_2,V_0$ dual to $\alpha,\eta,\tau$ includes the geodesic vector field $X$, which preserves $\nu=\alpha\wedge\eta\wedge\tau=-\alpha\wedge d\alpha$.

For $w\in C^\infty(SM)$ put $g_w=\alpha^2+e^{2w}\eta^2$ on the pullback bundle and extend its components by degree zero. Put $u=Xw$ and take the connection given by
\begin{equation}\label{eq:8.1}
  \omega_w=\omega_h+\Theta,\quad \Theta=\begin{pmatrix}0&-u\eta\\u\eta&u\alpha+v\eta\end{pmatrix},\qquad v=H_2w-u(V_0w+I).
\end{equation}
The difference is semibasic and symmetric in its two lower base indices. On $\ker(\tau+u\eta)$ the off-diagonal entries vanish and $(\omega_w)^2{}_2=dw$ there, proving horizontal metricity. In the following, $\Ehat_w$ denotes \eqref{eq:7.1} with these data.
\begin{theorem}\label{stmt:8.1}
One has
\begin{equation}\label{eq:8.2}
  \Ehat_w-\Ehat_0=-\frac1{4\pi^2}\pi_*\big((X^2w)\nu\big).
\end{equation}
Every smooth two-form $\rho$ of integral $\chi(M)$ equals $\Ehat_{w_0}$ for some $w_0=\varphi\circ \pi$ unique up to a constant among base functions. For every other solution $w$,
\[
  \mathscr E(w)=\mathscr E(w_0)+\mathscr E(w-w_0),\qquad \mathscr E(w)=\frac1{4\pi^2}\int_{SM}(Xw)^2\nu.
\]
Thus all minimizers among the solutions are $w_0+z$ with $Xz=0$.
\end{theorem}
\begin{proof}
Put $A_1=\tau+u\eta$. In the moving frame $U,V$ have components $(0,A_1)$, so $\omega_3=0$. The curvature term in \eqref{eq:7.3} is
\[
  \omega_1=-2A_1\wedge dA_1=2(K-Xu+u^2)\nu.
\]
To compare the connection terms use a common pullback reference connection. After fiber integration the difference of the terms $\omega_{\mathrm{tr}}$ equals
\[
  \pi_*\big(2\Alt(\Theta,\Omega_h)+\Alt(\Theta,d^{D^h}\Theta)\big)
\]
where $D^h$ denotes the Chern connection. Indeed, expand the affine curvature variation. Triple semibasic products vanish. Integration by parts in the cross term with $D^h-D_*$ gives the second copy of $\Alt(\Theta,\Omega_h)$, since the product of the two connection differences has zero fiber integral. The off-diagonal entries of $\Omega_h$ are $\mp d\tau$ and $(\Omega_h)^1{}_1=0$. Thus $\Alt(\Theta,\Omega_h)=0$ by $\eta\wedge d\tau=0$. The commutator with $\omega_h$ in $d^{D^h}\Theta$ pairs to zero with $\Theta$ by \eqref{eq:8.1}. The remaining term is $2u\eta\wedge d(u\eta)=-2u^2\nu$. This cancels the square in $\omega_1$ and proves \eqref{eq:8.2}.

Disintegrate $\nu$ into area $d\mu_F$ and conditional angular measure $d\vartheta_x$ of mass $2\pi$. In the normalization of Barthelmé \cite[Theorem A and Definition 3.1, preprint]{3},
\[
  \Delta_F\varphi=\frac1\pi\int_{S_xM}X^2(\varphi\circ \pi)\,d\vartheta_x,\qquad \Ehat_{\varphi\circ \pi}=\Ehat_0-\frac1{4\pi}\Delta_F\varphi\,d\mu_F.
\]
This Laplacian is symmetric and elliptic. Its kernel consists of constants by integration by parts and connectedness. The Fredholm alternative and elliptic regularity give the asserted base solution. For any smooth test function $\psi$ on $M$, invariance of $\nu$ gives
\[
  \int_M\psi(\Ehat_w-\Ehat_0)=\frac1{4\pi^2}\int_{SM}X(\psi\circ \pi)Xw\,\nu.
\]
Subtract the two solution identities and take $\psi=\varphi$. The energy cross term vanishes. Positivity gives the description of all minimizers.
\end{proof}
\subsection{Local prescription in dimension four}
Return to a Riemannian metric $h$ on a four-manifold. In \eqref{eq:4.4} replace $a$ by $e^\varphi$ for a smooth function $\varphi$ on $M$. Set $Q=\Id-u\otimes u^\flat$, $z=\nabla^h\varphi$ and $H_2=\nabla^hz$ in this subsection. Let $G=\Ric^\sharp-\tfrac12\Scal\,\Id$ be the Einstein endomorphism. Use the semibasic connection
\begin{equation}\label{eq:8.3}
  \Dhat_\varphi=D_*+A,\qquad A_ZW=d\varphi(Z)QW+d\varphi(W)QZ-h(QZ,W)z.
\end{equation}
The subscript $Z$ denotes the base direction. In particular $A_Zu=d\varphi(u)QZ$. This connection is symmetric in its lower indices. On the horizontal space $\ker(\Dhat_\varphi Y)$ it preserves $g_{e^\varphi}$. Indeed, the change in horizontal lift from $D_*$ is the negative vertical lift of $A_ZY$. Writing $a=e^\varphi$, the derivative of $g_a$ along the new lift with respect to $D_*$ is
\[
  2a^2d\varphi(Z)h(Q\cdot,\cdot)+(a^2-1)d\varphi(u)\,u^\flat\odot(QZ)^\flat,
\]
where $\odot$ sums the two orders. This is precisely $g_a(A_Z\cdot,\cdot)+g_a(\cdot,A_Z\cdot)$ by \eqref{eq:8.3}. Throughout the family $\lambda=h(Y,\cdot)$ and $\Sigma=S_hM$. Denote the density by $\Ehat_\varphi$.
\begin{theorem}\label{stmt:8.2}
The density for \eqref{eq:8.3} satisfies
\begin{align}
\label{eq:8.4}\Ehat_\varphi&=e(h)+\frac{\Div_h J_\varphi}{32\pi^2}\,dV_h,\\
J_\varphi&=6Gz+4\big((\tr H_2)z-H_2z\big)+2|z|^2z.\notag
\end{align}
If $G$ is everywhere positive definite or everywhere negative definite, every smooth four-form of integral $\chi(M)$ sufficiently close to $e(h)$ in $C^{0,\alpha}$, $0<\alpha<1$, is obtained for a unique sufficiently small mean-zero $\varphi$ in $C^{2,\alpha}$. This solution is smooth.
\end{theorem}
\begin{proof}
Use $\Dhat_t=D_*+tA$ and $g_{e^{t\varphi}}$ on $[0,1]\times \Sigma$. With ordinary differentiation in $t$, the forms $U,V$ have no $dt$ component and $V=hU$ in components. The curvature is $R_t+P_t+dt\wedge A$ in the moving horizontal splitting. The closed form in the proof of Theorem~\ref{stmt:7.1}, after normalized fiber integration, is $\Ehat_{t\varphi}+dt\wedge\Xi_t$. Thus $\partial_t\Ehat_{t\varphi}=d\Xi_t$. Taking the coefficient of $dt$ in the terms of full fiber degree in \eqref{eq:7.2} gives
\begin{equation}\label{eq:8.5}
  \Xi_t=-\frac6{24(2\pi)^4}\pi_*\big(\Alt(A,L,P_t,P_t)+\Alt(A,L,B,R_t)\big).
\end{equation}
The connection comparison term needs three mixed factors to reach vertical degree three, so it contributes no $dt$. Moving $dt$ and $A$ past $L$ produces two cancelling signs.

We give the contraction details. At the point take a normal oriented frame numbered $0,1,2,3$ with $u=e_0$. Write $\xi^i$ for the horizontal coframe, $U=(0,v^1,v^2,v^3)^\top$ and $dS=v^1\wedge v^2\wedge v^3$ on the fiber. View $A=A(z,Q)$ as bilinear in its indicated parameters and set $A_a=A(z,-e_0e_a^\top-e_ae_0^\top)$ for $1\le a\le3$. Then
\begin{align*}
A^i{}_j&=Q^i{}_j d\varphi+z_jQ^i{}_k\xi^k-z^iQ_{jk}\xi^k,\\
P_t&=tP_1,\qquad P_1=\sum_{a=1}^3 v^a\wedge A_a,\qquad R_t=\Omega_h+tR_1+t^2R_2,\\
R_1&=\sum_{i=0}^3\xi^i\wedge A(H_2e_i,Q),\qquad R_2=A\wedge A-z_0\sum_{a=1}^3\xi^a\wedge A_a.
\end{align*}
The last term comes from $du^a=v^a-tz_0\xi^a$ at this point. For a horizontal matrix two-form $R'$ the contraction simplifies to
\begin{equation}\label{eq:8.6}
  \Alt(A,L,B,R')=-2\varepsilon_{ijkl}A^i{}_j\wedge(R')^k{}_l\wedge dS.
\end{equation}
Indeed, substitute $L^i{}_a=v^iu_a-u^iv_a$ and $B^j{}_b=v^j\wedge v_b$, with $v^0=0$. Antisymmetrization of $L^i{}_a\wedge B^j{}_b$ in both $i,j$ and $a,b$, each with a factor $1/2$, gives $\tfrac12\varepsilon_{ijab}dS$. The two remaining alternating symbols give \eqref{eq:8.6}.

Write the full fiber component of each contraction as $\iota_W dV_h\wedge dS$. Its probability mean over directions is
\begin{equation}\label{eq:8.7}
\begin{array}{ll}
\text{Contraction}&\av W\\ \hline
\Alt(A,L,B,\Omega_h)&-6Gz\\
\Alt(A,L,B,R_1)&-8((\tr H_2)z-H_2z)\\
\Alt(A,L,B,R_2)&-6|z|^2z\\
\Alt(A,L,P_1,P_1)&0.
\end{array}
\end{equation}
For the first line insert $\av Q=3\Id/4$ in \eqref{eq:8.6}. Contraction with $(\Omega_h)^k{}_l=\tfrac12R^k{}_{lab}\xi^a\wedge\xi^b$ gives $3\Scal\,z-6\Ric^\sharp z$. The other three lines can be obtained from two components each. Take $|z|=1$, $z=xe_0+be_1$, $x^2+b^2=1$, and $H_2=d\Id+(c-d)zz^\top$. To read $W^i$ take $(-1)^i$ times the coefficient of $\xi^0\wedge\cdots\wedge\widehat{\xi^i}\wedge\cdots\wedge\xi^3\wedge v^1\wedge v^2\wedge v^3$. For the two $R$ terms use \eqref{eq:8.6}. For the last term insert $P_1$ and move both vertical factors to the right, giving
\[
  \Alt(A,L,P_1,P_1)=-\sum_{a,j=1}^3\Alt(A,L,A_a,A_j)\wedge v^a\wedge v^j.
\]
The two minors for each term after using $x^2+b^2=1$ are
\[
\begin{array}{c|rr|l}
 &W^0&W^1&h(W,z)\\\hline
R_1&-48dx&-16db&-16d(1+2x^2)\\
R_2&-24x&0&-24x^2\\
P_1,P_1&0&0&0.
\end{array}
\]
The round mean satisfies $\av{x^2}=1/4$. The averaged cubic vector in $z$ is proportional to $|z|^2z$ by orthogonal equivariance. The average linear in both $H_2$ and $z$ must be a linear combination of $(\tr H_2)z$ and $H_2z$, as follows by diagonalizing $H_2$ and applying coordinate reflections and permutations. Since $c,d$ are independent, the scalar tests determine both coefficients. This proves \eqref{eq:8.7}.

Multiplying \eqref{eq:8.7} by the sphere area $2\pi^2$ in \eqref{eq:8.5} gives
\[
  \Xi_t=\frac1{32\pi^2}\iota_{6Gz+8t((\tr H_2)z-H_2z)+6t^2|z|^2z}dV_h.
\]
Integration in $t$ gives \eqref{eq:8.4}, since the initial density is $e(h)$. By the contracted Bianchi identity and the divergence formula for the Hessian,
\[
  \begin{aligned}\Div J_\varphi&=6\av{G,H_2}+4\big((\tr H_2)^2-|H_2|^2-\Ric(z,z)\big)\\ &\qquad+2|z|^2\tr H_2+4h(H_2z,z).\end{aligned}
\]
In particular the operator is second order. On the mean-zero Hölder spaces $C_0^{2,\alpha}\to C_0^{0,\alpha}$ its derivative at zero is $6\Div(G\nabla\cdot)$. Definiteness gives ellipticity and the kernel on all functions consists of the constants by integration by parts. Formal self-adjointness and the Fredholm alternative give an isomorphism on the indicated spaces. The implicit function theorem proves the local claim. In a sufficiently small neighborhood the linearization stays uniformly elliptic. Difference quotients and Schauder regularity give smoothness for smooth data.
\end{proof}
\begin{example}\label{stmt:8.3}
On the round $S^4$ let $s$ be the fifth coordinate and $\varphi=cs$. Using $G=-3\Id$, $\nabla^2s=-sh$ and $|\nabla s|^2=1-s^2$ yields
\[
  32\pi^2\frac{\Ehat_{cs}}{dV_h}=24+72cs+12c^2(5s^2-1)-12c^3s(1-s^2).
\]
The average of $s^2$ is $1/5$, so the integral is $2$ for every $c$. At $c=2$ the polynomial is $-24$ on the equator and $360$ at the north pole. Thus even with the energy $g(Y,Y)$ fixed, the local Euler density can change sign.
\end{example}

\clearpage
\section{Concluding remarks}
The same transverse scaling has different effects on the two constructions. For constant $a$, the semibasic connection in \eqref{eq:8.3} is $D_*$ and $\lambda=h(Y,\cdot)$, so \eqref{eq:7.1} gives the Riemannian density directly. The full metric connection has the nonzero vertical curvature in \eqref{eq:4.7} when $a\ne1$, and the two terms in \eqref{eq:4.6} vary separately. For variable scale, \eqref{eq:4.5} measures a mixed curvature contraction, while \eqref{eq:8.4} describes the change of a local Euler representative.

The rank problem in Question~\ref{stmt:6.6} concerns a different aspect of the same vertical connection. The cone family has vanishing skew deflection and can have nonzero vertical curvature. The rotation construction \eqref{eq:6.4} has zero vertical curvature and can have nondegenerate skew deflection. Identity \eqref{eq:6.2} relates the derivative of one tensor to the radial contraction of the other. The remaining existence problem concerns how the corresponding contact structures vary over the base.

\end{document}